\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Griffiths–Harris Degree Conjecture and Integral Abel–Jacobi Vanishing},
 pdfauthor={Sayed Barez},
 pdfsubject={Degrees of curves and integral cycle classes on very general complete intersections}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\cU}{\mathcal U}

\newcommand{\cD}{\mathcal D}
\newcommand{\homol}{\mathrm{hom}}
\newcommand{\torus}{\mathsf T}
\newcommand{\thim}{\mathsf A}
\DeclareMathOperator{\AJ}{AJ}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hdg}{Hdg}
\DeclareMathOperator{\res}{res}
\allowdisplaybreaks[2]
\title{The Griffiths--Harris Degree Conjecture\\and Integral Abel--Jacobi Vanishing}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $Y$ be a very general smooth hypersurface of degree $d\ge6$ in $\mathbb P^4_{\mathbb C}$. We prove that every curve on $Y$ has degree divisible by $d$, as conjectured by Griffiths and Harris. The image of the integral cycle class map in degree four has index $d$, and the Abel--Jacobi map on homologically trivial integral one-cycles vanishes. Starting from the torsion theorem of Green and Voisin, we construct a character of relative integral homology whose value on the absolute plane class records the degree modulo $d$. A weight bound on the complement of the cycle forces a period on a shrinking torus to vanish. Its intersection with a vanishing sphere has absolute value one, even after ramified base change. We extend the argument to odd-dimensional complete intersections under a torsion hypothesis on the Abel--Jacobi image.
\end{abstract}

\section{Introduction}\label{sec:intro}

In 1985 Griffiths and Harris \cite[p.~32]{gh} asked whether every
curve on a general threefold of degree $d\ge6$ in projective four-space
has degree divisible by $d$. They also asked about the Abel--Jacobi
class left after subtracting the corresponding multiple of a plane
section. We treat both questions for a very general hypersurface.
Throughout, \emph{very general} means outside a countable union of
proper Zariski closed subsets of the smooth parameter space.

\begin{thm}\label{th:gh}
Let $Y\subset\PP^4_{\C}$ be a very general smooth hypersurface of
degree $d\ge6$, and write $h=c_1(\mathcal O_Y(1))$. Then
\begin{equation}\label{eq:gh}
 \deg\CH_1(Y)=d\Z,\qquad
 \im\bigl(\cl:\CH^2(Y)\to H^4(Y,\Z)\bigr)=\Z h^2 .
\end{equation}
In particular $d$ divides the degree of every curve on $Y$. Moreover
\[
 \frac{\Hdg^4(Y,\Z)}{\cl(\CH^2(Y))}\simeq\Z/d\Z,\qquad
 \AJ_Y:\CH^2(Y)_{\homol}\longrightarrow J^2(Y)
                         \quad\text{is zero}.
\]
For a one-cycle $C$ with integer coefficients and degree $e$, and
any proper plane section $W$, the integral cycle $C-(e/d)W$ is
homologous to zero and has zero Abel--Jacobi class.
\end{thm}

For a very general sextic the degree group is therefore $6\Z$.
The class of a plane section realizes the positive generator. The
conclusion concerns integral cohomology and the intermediate Jacobian.
The questions about algebraic and rational equivalence of curves to
multiples of a plane section are stronger.

\subsection{Prior results and the integral issue}

Paulsen \cite[Conjecture~1 and Theorem~3]{paulsen} proved the degree
conjecture for a set of degrees of positive density, building on
Koll\'ar's specialization method. The smallest degree obtained by
that result is $5005$. The Hodge-theoretic input here is the theorem
of Green and Voisin \cite{green,voisin,nagel} that the Abel--Jacobi
image for a very general hypersurface as in Theorem~\ref{th:gh} is
torsion.

The two integral questions arise even with that input. If $\deg C=e$,
the cycle $dC-eW$ is homologically trivial whether or not $d$ divides
$e$. Its Abel--Jacobi value gives a rational cohomology class on the
complement of the supports. We use this class to define a character
\[
             \chi:H_4(\PP^4,Y;\Z)\longrightarrow\Q/\Z,\qquad
             \chi([\PP^2])=\frac{e}{d}\pmod{\Z}.
\]
The plane gives an absolute homology class of infinite order whose
image in the relative group has order $d$. This image has zero
boundary. Testing only boundaries can therefore lose the degree
obstruction.

We show that $\chi$ vanishes on a filling of a three-torus in a
degenerating fiber. The torus meets a vanishing sphere once.
Picard--Lefschetz variation then gives vanishing on integral thimbles.
The final lattice argument accounts for the image of the absolute
plane. Applied directly to a homologically trivial cycle, the same
construction kills its Abel--Jacobi value, including possible torsion.

\subsection{Odd-dimensional complete intersections}

We prove a statement that also explains the role of the degree bound.
Let $n=2m-1$ with $m\ge2$, let $N=n+c$, and let $Y\subset P=\PP^N_\C$
be a smooth complete intersection of multidegree $(d_1,\ldots,d_c)$
with $d_i\ge2$. Write $D=\prod_i d_i$ and $h=c_1(\mathcal O_Y(1))$.
For the fixed multidegree consider the two hypotheses
\begin{align}
 &\sum_{i=1}^c d_i\ge N+1,                                      \label{eq:degree}\\
 &\im\bigl(\AJ_Y:\CH^m(Y)_{\homol}\to J^m(Y)\bigr)
                \text{ is torsion for very general }Y.         \label{eq:torsion}
\end{align}
By adjunction, \eqref{eq:degree} says that the canonical bundle is
a nonnegative multiple of the hyperplane class.

\begin{thm}\label{th:ci}
Assume \eqref{eq:degree} and \eqref{eq:torsion}. For very general $Y$,
\begin{equation}\label{eq:ci}
 \deg\CH_{m-1}(Y)=D\Z,\qquad
 \cl(\CH^m(Y))=\Z h^m,\qquad
 \AJ_Y\bigl(\CH^m(Y)_{\homol}\bigr)=0 .
\end{equation}
The integral Hodge defect in degree $2m$ is cyclic of order $D$.
The image of the integral Deligne cycle class map is generated by
the class of a codimension-$m$ linear section.
\end{thm}

Nagel \cite[Theorem~4.1]{nagel} gives \eqref{eq:torsion} for the
multidegrees satisfying \eqref{eq:degree} outside the following
exceptions, up to permutation. These are the quintic threefold,
the threefold of type $(3,3)$, and the types $(a,2)$, $(a,2,2)$ and
$(2,2,2,2)$. For example, the degree group of curves on a very
general threefold of type $(4,3)$ in $\PP^5$ is $12\Z$.
For $n>3$ the theorem concerns cycles of dimension $m-1$.
The higher-dimensional question for arbitrary curves in
\cite[Conjecture~2]{paulsen} has a different range.

\section{A rational class on the complement}\label{sec:complement}

By integral weak Lefschetz, $H^{n-1}(Y,\Z)=\Z h^{m-1}$ and
$H_{n-1}(Y,\Z)\simeq\Z$. The latter group is identified with $\Z$
by evaluation of $h^{m-1}$. Poincar\'e duality therefore identifies
$H^{2m}(Y,\Z)$ with $\Z$ by the same degree pairing. The class
$h^m$ has degree $D$, so this cohomology group has type $(m,m)$.
Also $H^n(Y,\Z)$ is torsion-free by the universal coefficient theorem.

Fix a codimension-$m$ linear subspace $L\subset P$ and work where
$W=Y\cap L$ is transverse. For an integral cycle $C$ of dimension
$m-1$ with arbitrary integer coefficients, put $e=\deg C$. Choose
integers $k>0$ and $\ell$ with $ke=\ell D$, and set
\begin{equation}\label{eq:B}
                         B=kC-\ell W .
\end{equation}
The two choices we need are $(k,\ell)=(D,e)$ for degree divisibility
and $(k,\ell)=(1,0)$ for the Abel--Jacobi assertion when $e=0$.

Let $Z$ be the union of the supports of $C$ and $W$, even if the
coefficient of $W$ is zero, and let $U=Y\setminus Z$.
The cycle $B$ bounds an integral singular $n$-chain $\Gamma$ in $Y$.
Duality identifies $H_n(Y,Z;\Z)$ with $H^n(U,\Z)$ by restricting
to locally finite chains on $U$. Denote the class associated to
$\Gamma$ by $b_\Gamma$. The support sequence is
\begin{equation}\label{eq:support}
 0\longrightarrow H^n(Y,\Z)\longrightarrow H^n(U,\Z)
 \xrightarrow{\res} H_{n-1}(Z,\Z)
 \longrightarrow H^{n+1}(Y,\Z).
\end{equation}
Indeed $Z$ has real dimension $n-1$, and its top homology is free
on its irreducible components of top dimension. Use the compatible
duality and boundary conventions for which $\res(b_\Gamma)=B$ and
the class of $L$ with supports restricts to the class of $W$.

\subsection{The Betti lift}

Write $F^\bullet$ for the Hodge filtration. Omitting the conventional
Tate factor in the integral lattice, the intermediate Jacobian is
\[
       J^m(Y)=H^n(Y,\C)/(F^m H^n(Y,\C)+H^n(Y,\Z)).
\]
Since $n=2m-1$, the spaces $F^m$ and $\overline{F^m}$ are complementary.
Middle duality identifies $H^n(Y,\R)$, as a real vector space, with
the complex dual of $F^m H^n(Y,\C)$ by the middle pairing. Use harmonic
representatives for the metric induced from $P$. The functional
$\omega\mapsto\int_\Gamma\omega$ on $F^m H^n(Y,\C)$ determines
$a_\Gamma\in H^n(Y,\R)$ lifting $\AJ_Y(B)$. We take the order of
the pairing so that adding a closed integral chain changes $a_\Gamma$
by its integral dual. The same dual changes $b_\Gamma$ by restriction.
Changing fundamental chains by boundaries in $Z$ does not affect
these integrals, since $Z$ has real dimension less than $n$.
One may use fundamental chains pushed forward from resolutions.

If $\AJ_Y(B)$ is torsion, then $a_\Gamma\in H^n(Y,\Q)$. We obtain
\begin{equation}\label{eq:q}
              q_B=b_\Gamma-a_\Gamma|_U\in H^n(U,\Q).
\end{equation}
It is independent of the bounding chain, has residue $B$, and its
periods modulo $\Z$ on cycles in $U$ are the negatives of the Betti
evaluations of $\AJ_Y(B)$.

\subsection{Flatness in a family}\label{sec:flat}

Let $S$ be the full open of smooth ordered complete intersections
in the affine space of tuples of homogeneous equations. Let $T$ be a
smooth connected algebraic parameter space mapping dominantly and
submersively to $S$ and carrying a relative signed cycle as above.
For now assume that $W$ is transverse, the ambient pairs with the
supports and $L$ marked are topologically locally trivial, and the
components carrying the cycles have simultaneous resolutions with
constant multiplicities. Section~\ref{sec:spread} supplies these
conditions after stratification.

\begin{lem}\label{lem:flat}
Under \eqref{eq:torsion}, the classes $q_B$ define a single-valued
flat rational section on $T$.
\end{lem}
\begin{proof}
On a small contractible coordinate ball transport the relative class
of $\Gamma$ in the family of pairs. This makes $b_\Gamma$ flat.
The corresponding real lift $a_\Gamma$ varies continuously.
Indeed, trivialize the smooth family of the $Y$'s differentiably
and sweep the boundary components along a short segment from the
base point, using smooth trivializations of their proper resolutions.
Adding the resulting trace to the original chain gives a bounding
chain at the new point. In the pair over the segment this trace lies
in the total support, so the prism identity identifies the relative
class with the transported one. Harmonic representatives vary smoothly,
and the integrals on the compact sweeps vary continuously.

In flat integral coordinates the Abel--Jacobi value is thus a
continuous map to a fixed real torus. It is torsion off a countable
union of proper analytic subsets, by \eqref{eq:torsion} and
submersivity. The complement in the coordinate ball is path connected.
Indeed, the complex line through two of its points meets each excluded
subset in a discrete set, and a disk minus countably many points
is path connected. On this complement a continuous map to the
countable torsion subgroup is constant. Density gives constancy on
the ball, and its continuous lift is constant since the lattice is
discrete. In particular the lift is rational everywhere. Subtraction
in \eqref{eq:q} gives local flatness, and independence of the choice
of $\Gamma$ gives the asserted global section.
\end{proof}

\section{A character on the integral relative group}\label{sec:character}

Let $\lambda_L\in H^{n+1}(P,P\setminus L;\Z)$ be the supported
class of $L$, and use the same symbol for its image in
$H^{n+1}(P,U;\Z)$. Denote the connecting map for $(P,U)$ by
$\partial_P$. Set
\begin{equation}\label{eq:r}
        r_B=\frac{\partial_P q_B+\ell\lambda_L}{k}
                            \in H^{n+1}(P,U;\Q).
\end{equation}

\begin{prop}\label{prop:chi}
Reduction of the periods of $r_B$ modulo $\Z$ defines a flat
character
\begin{equation}\label{eq:chi}
             \chi_B:H_{n+1}(P,Y;\Z)\longrightarrow\Q/\Z .
\end{equation}
If $\epsilon$ is the image of $[\PP^m]\in H_{n+1}(P,\Z)$, then
$\chi_B(\epsilon)=\ell/k\bmod\Z$. For $k=1$, $\ell=0$, the character
equals minus the Betti evaluation of $\AJ_Y(C)$ on the boundary.
\end{prop}
\begin{proof}
The restriction of $\partial_Pq_B$ to $(Y,U)$ is the support class
of $B$ by \eqref{eq:support}. Hence the restriction of $r_B$ is the
integral support class of $C$. The homology sequence of the triple is
exact at the last two terms in
\[
 H_{n+1}(Y,U;\Z)\longrightarrow H_{n+1}(P,U;\Z)
       \longrightarrow H_{n+1}(P,Y;\Z)\longrightarrow0 ,
\]
since $H_n(Y,U;\Z)\simeq H^n(Z,\Z)=0$ by duality. Thus the ambiguity
in evaluating \eqref{eq:r} on a lift is integral. The pair maps are
compatible with transport, and $\lambda_L$ comes from the fixed
subspace $L$, proving flatness by Lemma~\ref{lem:flat}.

On absolute homology the connecting term is zero and the general
$m$-plane meets $L$ in one point. This gives the asserted value on
$\epsilon$. In the case $k=1$, $\ell=0$, evaluation on a lift is
evaluation of $q_B$ on its boundary in $U$. The integral term
$b_\Gamma$ in \eqref{eq:q} disappears modulo $\Z$, leaving precisely
the stated evaluation on the boundary in $Y$.
\end{proof}

The exact sequence of $(P,Y)$ takes the form
\begin{equation}\label{eq:lattice}
 0\longrightarrow (\Z/D\Z)\epsilon\longrightarrow H_{n+1}(P,Y;\Z)
       \xrightarrow{\partial} H_n(Y,\Z)\longrightarrow0 .
\end{equation}
Indeed $H_n(P,\Z)=0$ since $n$ is odd. The class dual to $h^{m-1}$
generates $H_{n+1}(Y,\Z)$ and maps to $D[\PP^m]$ in $P$.
Thus the two cases of Proposition~\ref{prop:chi} yield both conclusions
of Theorem~\ref{th:ci} once we prove vanishing of the entire character.

\section{The weight bound on an affine parameter curve}\label{sec:weights}

Let $A$ be a smooth connected affine algebraic curve mapping to the
good cycle parameter space $T$ of Section~\ref{sec:flat}. Write
$\cU\to A$ for the total space of the complements. It is smooth
and topologically locally trivial.

\begin{lem}\label{lem:weight}
The section $q_B$ is the restriction of a class
$\widetilde q\in W_{n+1}H^n(\cU,\Q)$. On a smooth projective
compactification of $\cU$ with simple normal crossings boundary,
this class restricts to zero in the complement of the boundary
inside every sufficiently small coordinate polydisk adapted to it.
\end{lem}

\begin{proof}
The space $A$ has the homotopy type of a graph. In the Leray spectral
sequence the differentials out of bidegree $(0,n)$ land in base
degree at least two, which vanishes for every local system.
The image of restriction
\[
                  H^n(\cU,\Q)\longrightarrow H^n(U_a,\Q)
\]
is therefore the full invariant subspace. In particular it contains
$q_B(a)$.

The weights of $H^n(U_a,\Q)$ are at most $n+1$. Indeed in
\eqref{eq:support} the projective term has weight $n$ and
$H^{n+1}_{Z_a}(Y_a,\Q)$ is pure of weight $2m=n+1$.
For the latter assertion, remove the singular loci and intersections
of distinct top components. The removed subset has complex codimension
at least $m+1$ in $Y_a$, so its support cohomology vanishes through
degree $2m+1$. Purity on the remaining disjoint smooth component
loci identifies the support term with a sum of copies of $\Q(-m)$.
By strictness of restriction for the weight filtration
\cite[\S\S2.3, 3.2]{deligne}, one can choose a lift in
$W_{n+1}H^n(\cU,\Q)$. A lift at one point restricts to the entire
flat section by connectedness.

Let $\overline{\cU}$ be a smooth projective compactification with
simple normal crossings boundary $E$. In Deligne's logarithmic
complex the weight filtration on cohomology is shifted by the
cohomological degree \cite[\S\S3.1--3.2]{deligne}. Explicitly,
\begin{equation}\label{eq:weight}
 W_{n+1}H^n(\cU,\C)=
 \im\left(
 \mathbb H^n\bigl(\overline{\cU},
     W_1\Omega^\bullet_{\overline{\cU}}(\log E)\bigr)
                         \longrightarrow H^n(\cU,\C)\right).
\end{equation}
The complex on the left allows at most one logarithmic differential
per term. On a small Stein coordinate polydisk its terms are coherent
and acyclic in positive sheaf degree. The restriction of the chosen
hypercohomology lift is therefore represented by a closed $n$-form
with at most one logarithmic factor.

If $E$ is given by $z_1\cdots z_r=0$ in this chart, the homology in
degree $n$ of its complement is generated by coordinate $n$-tori.
Shrink their radii simultaneously by a factor $\rho$. At least $n-1$
ordinary differentials supply factors of $\rho$, whereas a factor
$dz_i/z_i$ stays bounded on angular tangent vectors. The holomorphic
coefficients are bounded on a smaller polydisk. The integrals are
$O(\rho^{n-1})$ and are constant under shrinking. Since $n>1$ they
vanish, proving the assertion.
\end{proof}

\section{A simultaneous degeneration}\label{sec:degeneration}

The inequality \eqref{eq:degree} allows us to partition the $N+1$
homogeneous coordinates into $c$ nonempty blocks $I_i$ of sizes
$b_i\le d_i$. In fact, first assign one coordinate to each block
and then distribute the remaining $n+1$ among the available places.
Reorder so that $b_1\ge2$ and place $X_0$ in $I_1$. Choose coordinates
in which the vertex $[1:0:\cdots:0]$ lies outside $L$. Set
$L_0=\sum_{j=0}^N X_j$. Consider the family
\begin{equation}\label{eq:family}
       \left(\prod_{j\in I_i} X_j\right)L_0^{d_i-b_i}
                         =tD_i(X),\qquad 1\le i\le c ,
\end{equation}
where $D_i$ are real forms of degree $d_i$ sufficiently close to
$L_0^{d_i}$. At a fixed nonzero $t$ the tuple of equations ranges
over the whole coefficient space as the complex directions $D_i$
vary. Every real Euclidean ball is Zariski dense in that space.
We can therefore require the general member of \eqref{eq:family}
to meet any prescribed dense Zariski open of $S$. Further open
conditions on the directions will be imposed in
Section~\ref{sec:sphere}.

On $L_0=1$ near the vertex use the $N$ coordinates other than $X_0$.
Absorb $X_0/D_1$ into one of the remaining coordinates of the first
block and $1/D_i$ into one coordinate in each other block. This is
a holomorphic change of ambient coordinates near the vertex, since
the rescaled coordinates vanish there and the factors are units.
For the indicated real directions it preserves local positivity.
With $k_1=b_1-1$ and $k_i=b_i$ for $i>1$, the equations become
\begin{equation}\label{eq:blocks}
            \prod_{j=1}^{k_i}x_{ij}=t,\qquad
            k_i\ge1,\qquad\sum_i(k_i-1)=n .
\end{equation}

Fix a small coordinate polydisk in a contractible ball in $P$
disjoint from $L$. At a sufficiently small positive regular value
$t$, prescribe moduli in each block having product $t$ and lying
inside the polydisk. Use the first $k_i-1$ angles freely and let the
last angle be determined by the equation. The result is a real
$n$-torus $\torus_t\subset Y_t$. The allowable logarithms of the
moduli form a convex set. Interpolation therefore identifies all
these tori in homology, with orientations given by the free angles.

Fill $\torus_t$ by an integral chain in the ambient ball. The resulting
relative class
\begin{equation}\label{eq:F}
                  F_t\in H_{n+1}(P,Y_t;\Z),\qquad
                  \partial F_t=[\torus_t]
\end{equation}
is independent of the filling, since the ball is contractible.
It is also independent of the moduli, by adding the trace of the
isotopy in $Y_t$ and using contractibility once more. The supported
class $\lambda_L$ pairs trivially with a filling in this ball.

For a hypersurface in $\PP^4$ the local equation is
$x_1x_2x_3x_4=t$, with three free angles. For type $(4,3)$ in
$\PP^5$, use two blocks of size three. The equations at the vertex
are $x_1x_2=t$ and $x_3x_4x_5=t$, contributing one and two
free angles respectively.

\section{The angular class after ramification}\label{sec:ramification}

Take a finite \'etale multisection of the cycle family over a dense
open $S^\circ\subset S$. Its construction is given in
Section~\ref{sec:spread}. Restrict to \eqref{eq:family} after removing
the finitely many parameters outside the open, including zero.
Each connected component of the resulting cover is a smooth affine
curve. On completing such a curve, at any place over zero we can
choose a local coordinate $s$ with $t=s^a$, $a\ge1$, by taking a
local root of a unit.

\begin{prop}\label{prop:period}
At a common sufficiently small positive regular value $t$ the character
on every sheet of the cover satisfies
\begin{equation}\label{eq:period}
                            \chi_B(F_t)=0 .
\end{equation}
\end{prop}
\begin{proof}
We work first at one place above zero. On the analytic germ
$\prod_j x_{ij}=s^a$ choose positive numbers $\gamma_{ij}$ for
$j<k_i$, with sum strictly less than $a$ in each block, so that
these numbers together with $1$ are linearly independent over $\Q$.
Put $\gamma_{i k_i}=a-\sum_{j<k_i}\gamma_{ij}$. The tori
\begin{equation}\label{eq:moduli}
               |x_{ij}|=|s|^{\gamma_{ij}},\qquad
               \prod_j x_{ij}=s^a
\end{equation}
still use the $n$ original free angles. The map on their integral
angular lattices has columns $e_{ij}-e_{i k_i}$ for $j<k_i$.
Projection to the free coordinates is the identity. Thus the class
in \eqref{eq:F} occurs with multiplicity one for every $a$.

\medskip
\noindent\emph{Leading monomials.}
Evaluate a convergent series on the germ by substituting
\[
                     x_{i k_i}=s^a\Big/\prod_{j<k_i}x_{ij}.
\]
A monomial $s^p\prod_{i,j}x_{ij}^{u_{ij}}$ has new exponent vector
\[
 \left(p+a\sum_i u_{i k_i},\
                 (u_{ij}-u_{i k_i})_{i,\,j<k_i}\right).
\]
Group equal vectors before taking leading terms. The original
weights are strictly positive, so only finitely many monomials have
weight below any given bound. The series converges absolutely on
every sufficiently small torus. Distinct grouped vectors have distinct
weights by the rational independence just imposed.

A nonzero function on the reduced germ has a nonzero grouped
coefficient. Otherwise absolute convergence would give zero on the
open where all coordinates are nonzero. That open is dense, since
one can approach a point on the central fiber by keeping its nonzero
coordinates fixed and distributing the product among the remaining
coordinates of each block. The open is smooth and connected in a
small polydisk by convexity of the log radii and the connected angular
fibers over the punctured $s$-disk. In particular it belongs to a
single irreducible component.

The least nonzero grouped monomial now dominates uniformly in the
angles. If its weight is $\mu$ and the gap to the next weight is
$\varepsilon>0$, fix a sufficiently small radius $r_0$ at which
the series converges absolutely. For $|s|<r_0$ the absolute tail
is bounded by its absolute sum at $r_0$ times
$(|s|/r_0)^{\mu+\varepsilon}$. A nonzero function thus
has no zeros on the tori for all sufficiently small $|s|$. Applying
this to one nonzero local equation of a proper analytic subset
avoids the entire subset.

\medskip
\noindent\emph{One chart of the compactification.}
Take the main component of the closure of the family of $Y$'s over
the completed parameter curve. The support has proper closure in
this component. On its dense open complement over the affine curve,
we have the comparison with the smooth projective compactification
of $\cU$ in Lemma~\ref{lem:weight}. Embed that compactification in
projective space. On an affine neighborhood of the vertex the
rational comparison map is represented by a tuple of regular
functions after clearing denominators. Its restriction to the germ
is a tuple of convergent series, not all identically zero, since
the nonzero-$s$ part is open in the main component.

Avoid the support and the indeterminacy loci by the preceding
leading-term argument. Among the nonzero members of the tuple select
one of smallest leading weight. Every member with that weight has
the same leading monomial, including its angular character. Dividing
by the selected member shows that all projective ratios converge
uniformly to constants. Consequently each torus lies entirely in a
single adapted polydisk of the compactification for small $|s|$,
and lies off its boundary.

By Lemma~\ref{lem:weight} the resulting period of $q_B$ is zero.
The filling in the ball represents a lift of $F_t$ to
$H_{n+1}(P,U;\Z)$ because its boundary misses $Z$. Since the ball
misses $L$, \eqref{eq:r} gives
\[
                  \chi_B(F_t)=\frac1k\int_{\torus_t}q_B
                                      \pmod{\Z}=0 .
\]
All estimates hold uniformly in the argument of $s$. For a fixed
small positive $t$, the different roots of $s^a=t$ give all local
sheets at that place. There are finitely many places and sheets.
Take $t$ small enough for them all. The moduli may differ between
sheets, but the class $F_t$ is the same by \eqref{eq:F}.
\end{proof}

\section{A vanishing sphere with intersection number one}\label{sec:sphere}

\begin{prop}\label{prop:sphere}
The directions $D_i$ in \eqref{eq:family} can be chosen so that at the
base point of Proposition~\ref{prop:period} there is a transported
ordinary vanishing sphere $\delta$ with
\begin{equation}\label{eq:unit}
                        (\partial F_t,\delta)=\pm1 .
\end{equation}
Here the pairing is the integral middle intersection form on $Y_t$.
\end{prop}

\begin{proof}
First set $D_i=L_0^{d_i}$ and restrict to the positive simplex
$X_j>0$, $\sum_j X_j=1$. For $t>0$ put
\[
 X_j=t^{1/b_i}\exp(v_j)\quad(j\in I_i),\qquad
                      \sum_{j\in I_i}v_j=0 .
\]
The block product equations then hold. The remaining equation is
\begin{equation}\label{eq:convex}
      \Phi_t(v)=\sum_{i=1}^c t^{1/b_i}
                 \sum_{j\in I_i}\exp(v_j)=1
\end{equation}
on a real vector space of dimension $N+1-c=n+1$. The Hessian is
positive definite. The function is proper, since an unbounded
sequence in a block with coordinate sum zero forces its largest
coordinate to be unbounded. Its unique minimum is at $v=0$, with
value $\sum_i b_i t^{1/b_i}$. This value increases strictly from
zero to infinity.

Let $t_*$ be the unique value at which the minimum is one.
For $0<t<t_*$ the level is a smooth $n$-sphere, by radial projection
from the minimum. At $t_*$ the Hessian in $v$ is nonsingular and
the derivative of the minimum with respect to $t$ is positive.
The logarithmic coordinates used in \eqref{eq:convex} are holomorphic
locally there, after choosing branches. The complex fiber has an
ordinary double point with transverse smoothing parameter. The
real sphere shrinking to it represents its vanishing sphere.

Fix a small $t_0\in(0,t_*)$ and a torus in the vertex chart at $t_0$.
The torus meets the positive sphere at just its all-positive point,
since specifying the moduli determines a unique positive tuple
in \eqref{eq:blocks}. In the free coordinates of the smooth fiber,
the real tangent directions of the sphere are radial and the
tangent directions of the torus angular. The intersection is
transverse with multiplicity one.

\medskip
\noindent\emph{Perturbation of the family.}
The initial equations may have other singularities away from the
simplex. The local node persists under sufficiently small real
perturbations of the $D_i$, at a nearby real parameter, by the
implicit function theorem for the critical point and its critical
value. The Morse lemma with parameters identifies its vanishing
sphere. On the compact interval from $t_0$ to the boundary of that
Morse neighborhood, the real levels have compact union in the
interior of the simplex. The equations have full rank there.
A compact tubular neighborhood of this union and smooth triviality
give the deformed spheres. The vertex chart still preserves positivity,
so the transverse intersection at $t_0$ persists with its unit
intersection number.

\medskip
\noindent\emph{The one-node locus.}
Write $\mathcal V$ for the affine coefficient space of all tuples
and $\Delta=\mathcal V\setminus S$. Consider the incidence of tuples
with a marked common zero $x$ and a projective dependence among the
differentials at $x$. The dependence parameter lies in the
projectivization of the dual of $\bigoplus_i\mathcal O_P(d_i)$ at
$x$. For a fixed point and dependence, arbitrary first jets impose
$c$ independent value conditions and $N$ independent linear conditions
on the derivatives. This is a vector bundle over an irreducible
base of dimension $N+c-1$, so the incidence is irreducible of
dimension $\dim\mathcal V-1$. Its projection is proper with image
$\Delta$.

There is a tuple having precisely one ordinary double point and
no other singularity. Choose $c-1$ general equations through a fixed
point, giving a smooth partial intersection. Choose the remaining
equation with a double point there. Its linear system has no base
points elsewhere and supplies arbitrary quadratic terms at the
point because the degree is at least two. Bertini and nondegeneracy
give the assertion. At such a tuple the marked point and dependence
are unique, and the local discriminant is smooth by the Morse
description and the freedom to vary the value of the last equation.
The one-node condition is open on the discriminant by this description
and properness. Thus $\Delta$ is an irreducible hypersurface with
a connected one-node open $\Delta^\circ$, and the complement of
$\Delta^\circ$ in $\Delta$ has codimension at least two in $\mathcal V$.

For each fixed $t\ne0$ the map from the directions $(D_i)$ to the
tuple at $t$ is an affine isomorphism. Allowing $t$ to vary adds
only one dimension to the incidence with
$\Delta\setminus\Delta^\circ$. Hence general directions avoid that
set for all $t\ne0$. We can choose them in the small real ball
above, also requiring that $t_0$ lie in $S^\circ$ and that the
generic tuple belong to $S^\circ$. The persistent node is now
the only singularity of its fiber.

Any other excluded parameters on the path from $t_0$ to the nodal
value can be bypassed by small complex detours. Indeed the spheres
have neighborhoods of smooth submersion over these detours, so the
transport agrees with the local transport across the omitted values.
The same applies to the vertex tori between $t_0$ and a sufficiently
small positive $t$. In the local equations one lets the product angles
follow $\arg t$. This transports the intersection calculation to the
fiber of Proposition~\ref{prop:period} and proves \eqref{eq:unit}.
\end{proof}

\section{Generation of the integral relative group}\label{sec:thimbles}

All homology groups in this section have coefficients in $\Z$. Fix
a base point as in Propositions~\ref{prop:period} and~\ref{prop:sphere}
and abbreviate $F=F_t$. A thimble is the relative $(n+1)$-class
swept out by a vanishing $n$-sphere as it collapses along a path to
an ordinary node. We view it in the ambient pair $(P,Y)$.

\subsection{From one torus to all thimbles}

The inclusion $S^\circ\hookrightarrow S$ is surjective on fundamental
groups, since loops can be moved off a proper complex algebraic subset.
Fix a sheet over the base point and let $\chi$ be its character.
For any monodromy operator $g$ of the full smooth family,
\begin{equation}\label{eq:allg}
                              \chi(gF)=0 .
\end{equation}
Indeed, represent $g$ by a loop in $S^\circ$ and lift the loop
backwards from the fixed sheet. The starting sheet also kills $F$
by Proposition~\ref{prop:period}, and flatness gives \eqref{eq:allg}.
This uses all sheets individually.

Let $g_0$ be a meridian about the node of Proposition~\ref{prop:sphere}
with transported thimble $\thim$ and boundary $\delta$.
Relative Picard--Lefschetz variation gives
\begin{equation}\label{eq:var}
            g_0F-F=\pm(\partial F,\delta)\thim .
\end{equation}
We justify the equality in the relative group, where a possible
absolute summand matters. On a transverse disk at the node,
trivialize the embedded pair away from a Milnor ball using smooth
triviality and isotopy extension. The outside trivialization is over
the full disk and can be used in a collar of the ball. The monodromy
is then supported inside the ball. Subdividing a relative chain
along that collar shows that its variation comes from the local
relative group of the ball and its smooth Milnor fiber. This group
is infinite cyclic generated by the local thimble. Its boundary
maps to $\delta$, of infinite order by \eqref{eq:unit}. The ordinary
integral Picard--Lefschetz formula on the boundary
\cite{lamotke} therefore determines the integer coefficient uniquely.
Transport along the path back to the base point proves \eqref{eq:var}.

Apply $\chi$ to every translate of \eqref{eq:var}. By \eqref{eq:allg}
both terms on the left have zero value. Since the intersection is a
unit, $\chi$ kills $\thim$ and all its translates. Local thimbles
transport up to sign along the connected locus $\Delta^\circ$,
and changing the path from the base point acts by monodromy.
Thus $\chi$ vanishes on every ordinary nodal thimble of the full
family.

\subsection{The absolute class in a pencil}

\begin{prop}\label{prop:generate}
The classes of the ordinary nodal thimbles generate $H_{n+1}(P,Y)$
over $\Z$.
\end{prop}
\begin{proof}
Transport the smooth fiber to a general member of a Lefschetz
pencil on a smooth partial intersection $X$ cut out by $c-1$
of the equations. For $c=1$ take $X=P$. Then $\dim X=n+1$.
Vary the remaining equation in a general pencil of its prescribed
degree. The double-point construction in Section~\ref{sec:sphere}
on $X$ and transversality give a pencil with smooth axis $Z'$ of
dimension $n-1$ and only single ordinary nodes in its singular
members. The relative classes of these thimbles, mapped to $(P,Y)$,
are among those just considered. Paths in the projective pencil
can be lifted to paths of defining equations after choosing local
scalars.

Blow up $Z'$ in $X$ to obtain $f:\widehat X\to\PP^1$. The strict
transform of a regular fiber identifies with $Y$, since the axis
is a Cartier divisor on it. Let $D_+$ be a closed disk containing
all critical values in its interior and put $M_+=f^{-1}(D_+)$.
Choose $Y$ over a point of its boundary. By the Lefschetz handle
description \cite{lamotke}, $H_{n+1}(M_+,Y)$ is generated by the
thimbles. Indeed retract the disk onto disjoint paths from that
point to small disks around the critical values, with the paths
meeting only at their initial point. Each complex Morse critical
point attaches one real $(n+1)$-cell.

For the complementary disk, excision and triviality of the smooth
fibration give the exact segment
\begin{equation}\label{eq:disks}
 H_{n+1}(M_+,Y)\longrightarrow H_{n+1}(\widehat X,Y)
   \xrightarrow{\,u\,} H_{n+1}(\widehat X,M_+)
                 \simeq H_{n-1}(Y).
\end{equation}
The last isomorphism is the relative disk formula. The exceptional
divisor is $Z'\times\PP^1$ with its second projection because the
normal bundle of the axis is the sum of two copies of the same
line bundle. Integral weak Lefschetz for the smooth ample divisor
$Z'\subset Y$ gives a surjection
$H_{n-1}(Z')\twoheadrightarrow H_{n-1}(Y)$.
For $\beta\in H_{n-1}(Z')$, the class
$\beta\times[\PP^1]$ in the exceptional product maps under $u$ to
the image of $\beta$, up to orientation. This follows by restricting
to the complementary disk, or by intersecting with one of its
fibers. Its blowdown lies in the axis and is zero in $H_{n+1}(X,Y)$.
Subtracting these exceptional classes puts any relative class in
$\ker u$ without changing its image in $H_{n+1}(P,Y)$.
Exactness of \eqref{eq:disks} reduces that image to thimbles.

It remains to prove surjectivity of
\[
             H_{n+1}(\widehat X,Y)\longrightarrow H_{n+1}(P,Y).
\]
On absolute homology in degree $n+1$ the map is onto, by degree one
and Poincar\'e duality for the blowdown, followed by integral weak
Lefschetz for $X\subset P$. Also the blowup formula gives
\[
             H_n(\widehat X)=H_n(X)\oplus H_{n-2}(Z')=0 ,
\]
since both degrees on the right are odd and below the respective
middle dimensions. Thus any boundary in $H_n(Y)$ lifts to a relative
class in $(\widehat X,Y)$. Subtract its image from a prescribed
class in $(P,Y)$ and lift the remaining absolute class by the
surjectivity just proved. This completes the integral generation
argument.
\end{proof}

In particular the character vanishes on the torsion summand generated
by $\epsilon$ in \eqref{eq:lattice} as well as on all classes with
nonzero boundary.

\section{Passage to all cycles}\label{sec:spread}

\begin{proof}[Proof of Theorem~\ref{th:ci}]
Consider the countable collection of finite products over $S$ of
relative Hilbert schemes, with fixed Hilbert polynomials and integer
coefficients. Fundamental cycles of the corresponding subschemes,
with signs and multiplicities, give every integral cycle of dimension
$m-1$. Restrict the base first to the open where $W$ is transverse.

Stratify each parameter space into smooth connected locally closed
pieces. On a dominant piece shrink to an open where the map to $S$
is submersive, the ambient pairs with their supports and $L$ marked
are topologically locally trivial, and resolutions of the top
components spread smoothly with the prescribed multiplicities.
For the last condition one may first separate the geometric generic
components by a finite extension of the parameter function field,
then spread their resolutions over a dense open of the resulting
cover. Shrinking makes that cover finite \'etale and surjective over
the chosen open of the piece. The local trivializations follow by
a compatible Whitney stratification and the first isotopy lemma
for the proper ambient family. Apply the same construction to the
smaller remainders by Noetherian induction. The closures of images
of the nondominant pieces form a countable collection of proper
closed exceptional sets in $S$.

On each connected dominant piece, or its chosen connected cover,
the degree $e$ is constant. Use \eqref{eq:B} with $(k,\ell)=(D,e)$.
If $e=0$, also use $(k,\ell)=(1,0)$. By Lemma~\ref{lem:flat} and
Proposition~\ref{prop:chi}, each resulting character is flat.
It is enough to test it at one point of this connected space.
A closed point of its generic fiber over $\C(S)$ has finite separable
residue field over $\C(S)$. Its closure gives, after shrinking the
base, a finite \'etale multisection mapping into the piece. We may
now choose the directions in \eqref{eq:family} for this particular
open. This order of choices permits a different test curve for each
piece without any simultaneous genericity requirement on the
directions.

Proposition~\ref{prop:period} gives zero on the integral filling on
every sheet. Proposition~\ref{prop:sphere}, equation~\eqref{eq:var}
and Proposition~\ref{prop:generate} then give $\chi_B=0$ on the whole
relative group. By flatness the same holds throughout the piece.
For the first choice of $(k,\ell)$, evaluation on $\epsilon$ gives
$e/D=0$ in $\Q/\Z$. Thus $D\mid e$. For the second, all integral
middle classes are boundaries by \eqref{eq:lattice}. Vanishing
of the character says that $a_\Gamma$ evaluates integrally on all
of $H_n(Y,\Z)$. Since $H_{n-1}(Y,\Z)$ is free, the universal
coefficient theorem identifies this with $a_\Gamma\in H^n(Y,\Z)$.
Hence $\AJ_Y(C)=0$.

Outside the countable exceptional union these assertions apply to
every signed cycle. They also hold for very general projective
tuples of equations. Indeed, the quotient map from affine tuples
by independent nonzero scalings is open. For each excluded closed
set, the parameters whose entire scaling fiber is excluded form a
proper closed subset. Off their countable union the scaling torus
over $\C$ contains a tuple avoiding all the exceptional sets.

The degree $D$ is attained by $W$, proving
\eqref{eq:ci} and the statement about the Hodge defect. Finally the
integral Deligne cycle class of a homologically trivial cycle is
its Abel--Jacobi class in the exact sequence \cite[\S0.4]{voisin}
\[
 0\longrightarrow J^m(Y)\longrightarrow
 H_{\cD}^{2m}(Y,\Z(m))\longrightarrow
 \Hdg^{2m}(Y,\Z(m))\longrightarrow0 .
\]
For any $C$ subtract the integral cycle $(e/D)W$. The difference has
zero Deligne class by what we have just proved. This gives the claimed
image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:gh}]
Take $m=2$, $c=1$, $N=4$ and $D=d$. For $d\ge6$ the numerical
hypothesis \eqref{eq:degree} holds and the Green--Voisin theorem
gives \eqref{eq:torsion}. Apply Theorem~\ref{th:ci}. Any two
proper plane sections represent $h^2$ in the Chow ring, so the
Abel--Jacobi assertion is independent of the chosen plane.
\end{proof}

\subsection{Scope of the conclusion}

The two hypotheses have distinct uses. The degree condition permits
the partition in \eqref{eq:family}. The torsion condition supplies
the flat rational class in \eqref{eq:q}. A quintic threefold
satisfies the numerical condition but the very general quintic
contains lines. Likewise on a threefold of type $(a,2)$ in $\PP^5$
a ruling plane of the smooth four-dimensional quadric cuts out a
curve of degree $a$, whereas the complete intersection has degree
$2a$. Both examples lie outside the stated torsion range.

The defect in Theorem~\ref{th:gh} disappears after tensoring with
$\Q$. Indeed the primitive integral generator of $H^4(Y,\Z)$ is
already represented over $\Q$ by $1/d$ times a plane section.
The conclusion measures the exact integral index.

\end{document}